\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[left=27mm,right=27mm,top=24mm,bottom=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Bernardo Quintero},
 pdftitle={A sharp transition for generalized Turán numbers with a growing forbidden part}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\ex}{\operatorname{ex}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\code}[1]{\texttt{\small #1}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{\bfseries A sharp transition for generalized Turán numbers with a growing forbidden part}
\author{Bernardo Quintero\\[-1pt]\small\href{https://orcid.org/0009-0001-4667-150X}{ORCID 0009-0001-4667-150X}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Fix integers $1\le b<s<a$. We determine the maximum number of copies
of $K_{b,a}$ in an $n$-vertex $K_{s,t}$-free graph asymptotically,
uniformly for $s\le t\le n$. If $t\sim Cn^{1-s/a}$ the answer is
\[
 (1+o(1))\frac{n^a}{b!\,a!}\max\{(s-1)_b,C^{ab/s}\},
\]
where $(s-1)_b$ is a falling factorial. The two terms come from a
split graph and a random graph. Below the transition by a fixed factor,
every maximizer contains a complete cut with one side of size $s-1$.
We also determine the leading term for complete multipartite uniform
hypergraphs when the critical scales of the unequal parts are separated.
The key estimate transfers a bound on the excess of high intersection
moments to lower intersections. The accompanying Lean proofs include
the uniform estimates, the complete-cut criterion and the multipartite bounds.
\end{abstract}

\section{The transition}

Write $\ex(n,J,F)$ for the maximum number of unlabelled, not necessarily
induced copies of $J$ in an $n$-vertex $F$-free graph. We use the same
convention for uniform hypergraphs. Labelled counts are counts of
injective edge-preserving maps. We write $(x)_j=x(x-1)\cdots(x-j+1)$.

Consider first the claw $K_{1,3}$. A vertex joined to all the others
gives $\binom{n-1}3$ claws. When $t$ is of order $n^{1/3}$,
a random graph with edge probability just below $(t/n)^{1/2}$
has a comparable number of claws and can avoid $K_{2,t}$.
Can a few vertices of very large degree and many of intermediate
degree together give a larger leading constant? The following theorem
shows that the better of the two constructions gives the answer.

\begin{theorem}\label{th:graph}
Fix integers $1\le b<s<a$ and put
\[
 A=(s-1)_b,\qquad \gamma=1-s/a,\qquad p=ab/s.
\]
Uniformly over integers $s\le t\le n$, as $n\to\infty$,
\begin{equation}\label{eq:graph}
 \ex(n,K_{b,a},K_{s,t})=(1+o(1))\frac{n^a}{b!\,a!}
 \max\left\{A,\left(\frac{t}{n^\gamma}\right)^p\right\}.
\end{equation}
\end{theorem}

For example, when $t\sim Cn^{1/3}$ the maximum number of claws is
$(1+o(1))\max\{1,C^{3/2}\}n^3/6$. More generally the switch occurs at
$t\sim A^{1/p}n^\gamma$. On the side where the split construction
dominates we can force all cross edges.

\begin{theorem}\label{th:structure}
Under the hypotheses of Theorem~\ref{th:graph} fix $0<C<A^{1/p}$.
For all sufficiently large integers $n$ and all integers $s\le t\le 1+C n^\gamma$,
every $K_{s,t}$-free graph with at least
\begin{equation}\label{eq:near}
 A(n-b)_a-\tfrac14 n^{a-1}
\end{equation}
labelled copies of $K_{b,a}$ contains a set of $s-1$ vertices joined
to its entire complement. If $b<s-1$ or $s=2$, these vertices are
universal. In particular the conclusion holds for every extremal graph.
\end{theorem}

The join of a clique of size $s-1$ to an independent set gives exactly
$A(n-b)_a$ labelled copies. Any $s$ vertices include an exterior vertex
and therefore have at most $s-1$ common neighbours. A counted copy with
an exterior vertex in its $b$-part is impossible since $a>s$.

\subsection{A multipartite version}

For $r\ge1$ write $K(u_1,\ldots,u_r,a)$ for the complete
$(r+1)$-partite $(r+1)$-uniform hypergraph with those class sizes. It
has as edges all transversals. The host need not be partite, and we
exclude every embedding of the forbidden hypergraph. Let
\[
 J=K(u_1,\ldots,u_r,a),\qquad F_t=K(s_1,\ldots,s_r,t).
\]
Fix the positive integers $u_i,s_i,a$, write $b=u_1$, $s=s_1$, and
assume
\begin{equation}\label{eq:hyp}
 b<s<a,\qquad s\le s_i,\qquad u_i\le s_i\quad(1\le i\le r).
\end{equation}
Define
\[
 p_i=a\prod_{j>i}\frac{u_j}{s_j},\qquad
 P=\frac{b p_1}{s},\qquad V=a+\sum_{j=2}^r u_j.
\]
The separation hypothesis compares only indices where the two
sizes differ. We require
\begin{equation}\label{eq:sep}
 p_1>s,\qquad
 \frac{p_i}{s_i}<\frac{p_1}{s}\quad\text{whenever } i\ge2,\ u_i<s_i .
\end{equation}
Any part of $J$ may be chosen as the last part of size $a$.
The remaining parts and the fixed parts of $F_t$ may be ordered
independently before testing the hypotheses.

\begin{theorem}\label{th:multi}
If \eqref{eq:hyp} and \eqref{eq:sep} hold, put $\gamma=1-s/p_1$ and
$A=(s-1)_b$. Uniformly over integers $s\le t\le n$ as $n\to\infty$,
\begin{equation}\label{eq:multi}
 \ex(n,J,F_t)=(1+o(1))\frac{n^V}{|\Aut J|}
       \max\left\{A,\left(\frac{t}{n^\gamma}\right)^P\right\}.
\end{equation}
Here $|\Aut J|=a!\prod_{i=1}^r u_i!\prod_h m_h!$, where $m_h$ is the
multiplicity of size $h$ among \emph{all} $r+1$ parts.
\end{theorem}

Two distinct vertices are in the same class precisely when no edge
contains both, which gives the automorphism factor. At $r=1$ we recover
Theorem~\ref{th:graph}. At $r=2$ an example with unequal middle classes
and two interchangeable counted classes is
\begin{equation}\label{eq:example}
 \ex(n,K(1,3,3),K(2,4,t))
 =(1+o(1))\frac{n^6}{72}
 \max\left\{1,\left(\frac{t}{n^{1/9}}\right)^{9/8}\right\}.
\end{equation}
Indeed $p_1=9/4$, $p_2=3$, and $|\Aut J|=1!\,3!\,3!\,2!$.

\subsection{Related results and the issue at the critical scale}

For fixed $t$ the graph asymptotic is due to Gerbner and Patkós
\cite[Theorem~1.5(ii)]{GP}. Their part~(iii) gives a complete cut
and stability for fixed $s\le t<a$. We allow $t$ to grow, including
the range $t\ge a$. The proof here is independent of those results.
For $b=1$, related work on degree powers for fixed forbidden graphs
includes Gao, Liu, Ma and Pikhurko~\cite{GLMP} and Hu, Lan and
Liu~\cite{HLL}. For general background on counting subgraphs see
Alon and Shikhelman~\cite{AS} and the survey of Gerbner and
Palmer~\cite{GPa}. Janzer, Longbrake and Yepremyan~\cite{JLY}
consider the regime where both counted part sizes exceed $s$, for
$s=2,3$ and sufficiently large $t$. For complete partite hypergraphs see
Ma, Yuan and Zhang~\cite{MYZ} and Chen, Liu, Yang and Ye~\cite{CLYY}.
The assumption $p_1>s$ allows the split construction to dominate
for small $t$.

Two elementary estimates help locate the issue. Let $D$ count common
neighbours of an ordered injective $a$-tuple and let $N$ count labelled
copies of $K_{b,a}$. Summing over those tuples,
\[
 N=\sum(D)_b,\qquad
 \sum(D)_s\le(n)_s(t-1)_a.
\]
Since $(D)_b\le A+(D)_s/(s-b)!$, it follows that
$N\le A(n)_a+n^st^a/(s-b)!$. Alternatively, $(D-s+1)_+^s\le(D)_s$
and the power mean and triangle inequalities give
\[
 N\le n^a\left(s-1+(t/n^{1-s/a})^{a/s}\right)^b .
\]
The first estimate suffices for $t/n^{1-s/a}\to0$ and the second for
$t/n^{1-s/a}\to\infty$. At a positive finite limit neither separates
the two contributions sharply. We do this by dividing the columns of
an incidence matrix according to their degrees.

Section~\ref{sec:transfer} develops the matrix estimate.
Section~\ref{sec:proofmulti} applies it one part at a time to prove
Theorems~\ref{th:graph} and~\ref{th:multi}. Section~\ref{sec:stab}
then recovers the complete cut in Theorem~\ref{th:structure}.
Section~\ref{sec:scope} discusses the limits of this conclusion and
the scope of the formal proofs.

\section{Transferring an intersection bound}\label{sec:transfer}

Take an $n$-by-$n$ zero--one matrix with $n\ge1$ and give its columns uniform
probability measure $\mu$. For an ordered list $f$ of $i$ distinct
rows let $D_f$ be the measure of their common columns. When we work
on a set of columns $Q$, intersect with $Q$ and keep the original
measure, so that $D_\varnothing=\mu(Q)$. Write
\[
 x_f=D_f/w^i,\qquad
 \E_i g=n^{-i}\sum_{f\text{ distinct}}g(f),\qquad
 M_i=\E_i x_f^a,\qquad e_i=\E_i(x_f^a-1)_+ ,
\]
where $0<w\le1$ and $z_+=\max(z,0)$. The sums use the same denominator
after restrictions. Unless specified otherwise all columns are used.

\begin{lemma}\label{lem:transfer}
Fix integers $a\ge2$ and $1\le b<k$. Put $Z=nw^a$ and $e=e_k$.
For every $\varepsilon>0$ there is $B\ge1$ depending only on
$a,b,k,\varepsilon$ with the following properties.
\begin{enumerate}
\item If $Z\ge B$, then $e_b\le\varepsilon+Be$.
\item If $a>k$, $Z\ge1$ and $nw\ge B$, then
\begin{equation}\label{eq:crit}
 M_b\le\max\{(k-1)_b/Z^b,1\}+\varepsilon+Be .
\end{equation}
\end{enumerate}
\end{lemma}

The linear dependence on $e$ allows us to average over many matrices,
including matrices whose individual intersection errors are large.

\subsection{One extension step}

For a prefix $f$ of length $i<k-1$ write $h=k-i$ and let $g$ range
over ordered lists of $h$ distinct fresh rows. For nonnegative weights
$u_j$ on the fresh rows, put $u_*=\max_j u_j$, with maximum zero for
an empty set of rows. Then
\begin{equation}\label{eq:extension}
 \sum_j u_j D_{fj}\le(h-1)u_*D_f+
 D_f^{1-1/h}\left(\sum_g\Big(\prod_{j\in g}u_j\Big)D_{fg}\right)^{1/h}.
\end{equation}
Indeed, on a common column of $f$, let $m$ be the total weight of the
fresh rows containing it. Choosing distinct rows successively gives
total weight at least $(m-(h-1)u_*)_+^h$ for the ordered completions.
Integrate over the common columns and apply Hölder's inequality.

For every prefix $f$ of length $i<k$, let $h=k-i$ and set
$e(f)=n^{-h}\sum_g(x_{fg}^a-1)_+$ using all columns. Thus
$\E_i e(f)=e$. Restricting the columns can only decrease this error. Since $(x-1)_+^a\le(x^a-1)_+$ for $x\ge0$,
Hölder gives
\[
 \frac{1}{n^h}\sum_g \Big(\prod_{j\in g}u_j\Big)x_{fg}
 \le\left(\frac1n\sum_j u_j\right)^h
   +e(f)^{1/a}\left(\frac1n\sum_j u_j^{a/(a-1)}\right)^{h(1-1/a)} .
\]
Here and below $\prod_{j\in g}$ is over the entries of the list.
In \eqref{eq:extension} divide by $n w^{i+1}$ and use
$i(1-1/h)+k/h=i+1$. On any chosen set $S_f$ of fresh rows, take
$u_j=x_{fj}^{a-1}$ where $x_{fj}>x_f^{1-1/h}$, and take $u_j=0$
elsewhere. The estimate $x^a-y^a\le a x^{a-1}(x-y)$ for $x\ge y\ge0$
now yields, with $Y_f=n^{-1}\sum_{j\in S_f}x_{fj}^a$,
\begin{equation}\label{eq:one}
 \frac1n\sum_{j\in S_f}
      (x_{fj}^a-x_f^{a(1-1/h)})_+
 \le a\left(\frac{(h-1)u_*x_f}{nw}
       +x_f^{1-1/h}e(f)^{1/(ah)}Y_f^{1-1/a}\right).
\end{equation}

Averaging the last product over prefixes bounds it by
\begin{equation}\label{eq:holder}
 M_i^{(1-1/h)/a}\,e^{1/(ah)}\,M_{i+1}^{1-1/a}.
\end{equation}
The moments may be restricted to the chosen prefixes and their
selected extensions. Since $x_{fj}\le x_f/w$, the average of the first
term in parentheses in \eqref{eq:one} is at most $(h-1)M_i/Z$.

For any fixed $z_0>0$, if $Z\ge z_0$ then
\begin{equation}\label{eq:bounded}
 M_i=O_{a,k,z_0}(1+e)\qquad (0\le i\le k-1).
\end{equation}
Indeed, average \eqref{eq:one} over all prefixes and add the baseline,
at most $M_i^{1-1/h}$ by Jensen's inequality. Here and below, one
may place the missing mass $1-(n)_i/n^i$ at zero when applying Jensen.
Young's inequality absorbs the term involving $M_{i+1}$
at the cost of a constant times $M_i^{1-1/h}e^{1/h}$, which is at
most a constant times $M_i+e$. Induct from $M_0\le1$.
In particular when $e=o(1)$ and $Z\to\infty$, both terms in the
averaged \eqref{eq:one} are $o(1)$. Since
$(x^{a(1-1/h)}-1)_+\le(x^a-1)_+$, we have $e_{i+1}\le e_i+o(1)$
and $e_b=o(1)$.

\subsection{The case of bounded \texorpdfstring{$Z$}{Z}}\label{sec:bounded}

Assume $a>k$, $e=o(1)$ and $z_0\le Z\le z_1$ for fixed positive
$z_0,z_1$, along a sequence with $n\to\infty$. Then $w\to0$,
$nw\to\infty$, and
\begin{equation}\label{eq:smallk}
 \max_{|f|=k}D_f\le w^k(1+n^k e)^{1/a}=o(1).
\end{equation}
In this maximum and throughout the proof a row list has no repetitions.

Fix $0<\eta<1$. Let $H$ be the set of columns of degree at least
$\eta nw$, let $W$ be its complement, and put $\alpha=\mu(W)$.
Call a row long if its total measure exceeds $\eta$ and short otherwise.
There are $O_{k,\eta}(1)$ long rows for large $n$. Indeed choose a fixed
integer $L$ with $L\eta>k-1$. Any $L$ long rows have total measure
exceeding $L\eta$, while outside the union of their $k$-fold
intersections they have pointwise multiplicity at most $k-1$.
By \eqref{eq:smallk} the exceptional union has measure $o(1)$.

\paragraph{High degree columns.}
Use the superscript $H$ for restriction to $H$. Each such common
column of an $i$-tuple $f$, $i<k$, gives at least
$(\eta nw/2)^{k-i}$ ordered completions for large $n$.
Summing $D_{fg}$ and using the bound for $e(f)$ yields
\begin{equation}\label{eq:dense}
 x_f^H\le (2/\eta)^{k-i}\bigl(1+e(f)^{1/a}\bigr).
\end{equation}
For $0\le i\le b-1\le k-2$ use \eqref{eq:one} on $H$ with
extensions satisfying $e(fj)\le1$. If $e(fj)>1$, then
$1+e(fj)^{1/a}\le 2e(fj)^{1/a}$, so \eqref{eq:dense} gives
$(x_{fj}^H)^a=O_\eta(e(fj))$. These omitted extensions contribute
$O_\eta(e)$ to the averaged $(i+1)$-moment since $\E_{i+1}e(fj)=e$.
For selected extensions $u_*=O_\eta(1)$. Restriction to $H$ only
reduces the moments in \eqref{eq:bounded}. Thus the averaged diagonal
term is $o(1)$ by $nw\to\infty$, and the remaining term is $o(1)$
by \eqref{eq:holder}.

Put $m_i=(1-\alpha)^{(k-i)/k}$. We have
$m_{i+1}=m_i^{1-1/(k-i)}$. Using
$(x^\theta-y^\theta)_+\le (x-y)_+^\theta$ for $0<\theta\le1$
and averaging, induction from $x_\varnothing^H=1-\alpha$ gives
\begin{equation}\label{eq:denseend}
 \E_b\big((x_f^H)^a-m_b^a\big)_+=o(1)
\end{equation}
for fixed $\eta$. In particular, the $H$ moment of tuples consisting
only of long rows is $o(1)$, since there are $O_\eta(1)$ such tuples.

\paragraph{Low degree columns and a short row.}
Now restrict to $W$. The normalized first moment
$\E_1 x_j^W$ is at most $\eta$ by the definition of $W$.
At the empty prefix use \eqref{eq:one} with only short rows.
The weights are at most $(\eta/w)^{a-1}$, so the first term costs
$O(\eta^{a-1}/Z)$. The contribution below the baseline is at most
$\E_1\min\{(x_j^W)^a,1\}\le\eta$. The mixed term is $o(1)$.
Thus the first $a$-moment restricted to short rows tends to zero
as $n\to\infty$ followed by $\eta\downarrow0$.

At subsequent steps retain all prefixes whose first row is short,
and all their extensions. If their moment is $R_i$, the baseline is
at most $R_i^{1-1/h}$, the first term costs $O(R_i/Z)$ and the other
term is $o(1)$. Induction and permutation of the short row into the
first position show that the $W$ moment on tuples containing a short
row is at most $\delta(\eta)+o(1)$ for some $\delta(\eta)\to0$.

\paragraph{Low degree columns and only long rows.}
Write $\mathcal L$ for the set of long rows. By \eqref{eq:smallk},
outside a set of columns of measure $o(1)$ at most $k-1$ rows in
$\mathcal L$ meet any column. Integrating the number of ordered
$b$-tuples of such rows gives
\begin{equation}\label{eq:long}
 \sum_{f\subseteq\mathcal L} D_f^W\le(k-1)_b\alpha+o(1),
 \qquad
 \E_b\ind_{\{f\subseteq\mathcal L\}}(x_f^W)^a
 \le\frac{(k-1)_b}{Z^b}\alpha^a+o(1).
\end{equation}
Here $f\subseteq\mathcal L$ means that every entry of $f$ lies in
$\mathcal L$. The second bound uses $D_f^W\le\alpha$.

Write $M_b^{\rm short}$ for the contribution to $M_b$ from tuples
meeting a short row and $M_b^{\rm long}$ for the remaining contribution.
Apply Minkowski's inequality to each class of tuples separately.
By \eqref{eq:bounded}, \eqref{eq:denseend}, the short-row estimate above
and \eqref{eq:long},
\begin{align*}
 M_b^{\rm short}&\le (1-\alpha)^{a(k-b)/k}+\delta_1(\eta)+o(1),\\
 M_b^{\rm long}&\le \frac{(k-1)_b}{Z^b}\alpha^a+o(1),
\end{align*}
where $\delta_1(\eta)\to0$ as $\eta\downarrow0$. Adding gives
\begin{equation}\label{eq:envelope}
 M_b\le (1-\alpha)^{a(k-b)/k}
       +\frac{(k-1)_b}{Z^b}\alpha^a+\delta_1(\eta)+o(1).
\end{equation}
Both powers of the two masses exceed one,
so the sum of the first two terms is at most
$\max\{1,(k-1)_b/Z^b\}$. First let $n\to\infty$ and then
$\eta\downarrow0$.

\begin{proof}[Proof of Lemma~\ref{lem:transfer}]
Were either assertion false, take violating matrices with $B\to\infty$.
Estimate \eqref{eq:bounded} forces $e\to0$. In the first assertion
$Z\to\infty$, so $e_b=o(1)$ as shown after \eqref{eq:bounded}.
In the second, $nw\to\infty$ and hence $n\to\infty$. Pass to a
subsequence where $Z$ is bounded or $Z\to\infty$. The former case
follows from \eqref{eq:envelope}, and the latter from $M_b\le1+e_b$.
Each contradicts the fixed positive $\varepsilon$.
\end{proof}

\section{Counting complete multipartite hypergraphs}\label{sec:proofmulti}

\subsection{The upper bound}
Let $G$ be an $F_t$-free $(r+1)$-graph. Put
\begin{equation}\label{eq:wi}
 T=\max\{t,n^\gamma\},\qquad
 w_i=(T/n)^{p_i/(a s_i)},\qquad Z_i=nw_i^a .
\end{equation}
We have
\[
 w_r^{s_r}=T/n,\qquad
 w_i^{s_i}=w_{i+1}^{u_{i+1}}\quad(i<r),\qquad
 Z_1=(T/n^\gamma)^{p_1/s}\ge1 .
\]
At each index $i\ge2$ with $u_i<s_i$, the separation condition gives
$Z_i\ge n^{1-(1-\gamma)p_i/s_i}\to\infty$ uniformly. No such estimate
is required where $u_i=s_i$.

For each $i$ fix an ordered injective placement of the first $i-1$
parts of sizes $s_1,\ldots,s_{i-1}$. Also place the last $r-i$ base
parts of sizes $u_{i+1},\ldots,u_r$. This latter placement is to be
averaged over, with denominator $n^{\sum_{j>i}u_j}$. All placements
are disjoint. Make a matrix with rows and columns both indexed by
$V(G)$. The entry at $x,y$ is one if $x,y$ are distinct and unused
and every transversal through the placed parts, together with $x,y$,
is an edge. If there are no placed parts the condition is simply
that $\{x,y\}$ is an edge. The normalized intersection of a nonempty list
$f$ of rows for the next part is
\[
 \frac{\#\{\text{vertices extending every transversal of the base with }f\}}
      {n w_i^{|f|}}.
\]
An invalid placement gives zero throughout.

For $i=r$ every list of $s_r$ rows has at most $t-1$ extensions,
so $e_{s_r}=0$. We claim inductively for $i=r,r-1,\ldots,2$ that the
average of $e_{u_i}$ is $o(1)$, uniformly in the fixed earlier
placements. Indeed, at level $i<r$, fix a list of $s_i$ rows and apply
the assertion at $i+1$. The normalizing factors agree by
$w_i^{s_i}=w_{i+1}^{u_{i+1}}$. Summing first over the placed later
parts and then over the $s_i$ rows, with the above denominators, shows
that the average of $e_{s_i}$ is $o(1)$. This also holds at $i=r$
by the base case. If $u_i=s_i$ the claim follows directly.
Otherwise use Lemma~\ref{lem:transfer}(1), first with fixed
$\varepsilon$ and then with $\varepsilon$ tending to zero.
The mass of all placements with our denominator is at most one.

At $i=1$ the same interchange of sums gives average $e_s=o(1)$, with
the base case alone sufficient if $r=1$. Here $nw_1\ge n^{1-1/a}$,
so Lemma~\ref{lem:transfer}(2) bounds the average of $M_b$ by
$\max\{A/Z_1^b,1\}+o(1)$. If a placed base admits $D$ extensions,
there are $(D)_a\le D^a$ choices for the final ordered part.
Consequently the labelled count is at most
\begin{align*}
 n^{\sum_{i>1}u_i}n^b(nw_1^b)^a
 \left(\max\{A/Z_1^b,1\}+o(1)\right)
 &\le (1+o(1))n^V\max\{A,Z_1^b\}\\
 &= (1+o(1))n^V\max\{A,(t/n^\gamma)^P\},
\end{align*}
where $A\ge1$ in the last equality. All errors are uniform in $t$.

\subsection{The two lower bounds}

Choose a set of $s-1$ special vertices and take every $(r+1)$-set
meeting this set as an edge. Each class of $F_t$ has size at least $s$,
so an embedding would have a transversal missing the special vertices.
Mapping the first class of $J$ into the special set and the others
outside gives at least
\[
 (s-1)_b(n-s+1)_V=(1-o(1))A n^V
\]
labelled copies.

For the second bound it suffices to consider $t\ge n^\gamma$. Put
$S=\prod_i s_i$, $e_J=a\prod_i u_i$, so $P=e_J/S$. Include each
$(r+1)$-set independently with probability
\[
 \pi=(1-n^{-\gamma/3})(t/n)^{1/S}.
\]
For any injective placement of the forbidden base, different candidate
vertices for the last part require disjoint sets of $S$ edges. Thus
the number of extensions is binomial with mean
$\lambda\le(1-n^{-\gamma/3})t$. Since
\[
 \frac{(t-\lambda)^2}{t+\lambda}\ge\tfrac12 t n^{-2\gamma/3}
     \ge\tfrac12 n^{\gamma/3},
\]
a Chernoff bound gives probability at most $\exp(-n^{\gamma/3}/2)$
of at least $t$ extensions. There are at most $n^{\sum_i s_i}$
placements to consider. Discarding graphs containing $F_t$ therefore
costs $o(1)$ in the expected labelled count, even bounding that count
by $n^{b+V}$ on discarded graphs. The original expectation is
\[
 (n)_{b+V}\pi^{e_J}
  =(1-o(1))n^{b+V}(t/n)^P
  =(1-o(1))n^V(t/n^\gamma)^P
\]
because $(1-\gamma)P=b$. Division by $|\Aut J|$ proves
Theorem~\ref{th:multi} and hence Theorem~\ref{th:graph}.
\hfill$\square$

\section{From the leading term to a complete cut}\label{sec:stab}

We now work with a graph, and prove Theorem~\ref{th:structure}.
Write $c=s-1$ and $z=C^{a/s}$, so $z^b<A$. Apply the matrix argument
to the adjacency matrix with $k=s$ and $w=(z/n)^{1/a}\le1$ once $n\ge z$. Then $Z=z$,
and every $s$ rows have at most $t-1\le n w^s$ common neighbours.
Thus $e=0$. The bounded-$Z$ argument of Section~\ref{sec:bounded}
allows $z<1$.

\subsection{Almost universal vertices}

Work along any sequence satisfying \eqref{eq:near}. Since
$\sum_f(nD_f)_a\le n^a Z^b M_b$, the hypothesis implies
$z^b M_b\ge A-o(1)$. Multiply the two bounds preceding
\eqref{eq:envelope} by $z^b$ and set $k=s$. For fixed $\eta$, this gives
\[
 z^b M_b^{\rm short}\le z^b(1-\alpha)^{a(s-b)/s}+\delta_2(\eta)+o(1),
 \qquad
 z^b M_b^{\rm long}\le A\alpha^a+o(1),
\]
where $\delta_2(\eta)\to0$ as $\eta\downarrow0$.
Since $z^b<A$ and the exponents exceed one, we have
\[
 (A-z^b)(1-\alpha)\le\delta_3(\eta)+o(1).
\]
It follows that the short-row contribution vanishes in the iterated
limit and
\begin{equation}\label{eq:saturate}
 \sum_{f\subseteq\mathcal L}(D_f^W)^a
 \ge A-\delta_4(\eta)-o(1),\qquad \delta_4(\eta)\longrightarrow0 .
\end{equation}
Here the contribution of $H$ to all-long tuples vanishes for fixed
$\eta$, by \eqref{eq:denseend} and Minkowski.

Fix $0<\kappa<1$. If at most $s-2$ rows have measure above $1-\kappa$,
then at most $(s-2)_b$ ordered tuples use only those rows. All others
have $D_f^W\le1-\kappa$. Using \eqref{eq:long} and
$x^a\le(1-\kappa)x$ on $[0,1-\kappa]$, we obtain
\[
 \sum_{f\subseteq\mathcal L}(D_f^W)^a
 \le (1-\kappa)(A+o(1))+\kappa(s-2)_b .
\]
This contradicts \eqref{eq:saturate} for sufficiently small $\eta$
and then sufficiently large $n$. Taking the $c$ rows of largest degree
gives a set $U$ of $c$ vertices each of degree $n-o(n)$.

\subsection{The cost of a missing adjacency}

Put $X=V(G)\setminus U$. Let $Y\subseteq X$ be the set adjacent
to all of $U$ and put $W'=X\setminus Y$. Write $D_1$ for the number
of missing adjacencies from $U$ to $X$, and $D_2$ for the number of
missing ordered adjacencies between distinct vertices of $U$. Set
$D=D_1+D_2$ if $b<c$ and $D=D_1$ if $b=c$. Thus
$|W'|\le D=o(n)$. Suppose $D\ge1$ along a subsequence.

Write $N(f)$ for the common neighbourhood of a tuple $f$, so
$|N(f)|=nD_f$. For each ordered distinct $b$-tuple $f$ in $U$ put
$e_f'=n-b-|N(f)|$. Each missing adjacency from $U$ to $X$ is witnessed
by $b(c-1)_{b-1}$ such tuples. When $b<c$ each missing ordered adjacency
$x\to y$ inside $U$ is witnessed by $b(c-2)_{b-1}$ tuples containing
$x$ and omitting $y$. A lost neighbour of any tuple is charged at most
$b$ times. Both applicable coefficients after division by $b$ are at
least one. Thus $\sum_{f\subseteq U}e_f'\ge D$.
Since $|N(f)|=n-o(n)$ for these tuples, telescoping
$(m)_a-(m-1)_a=a(m-1)_{a-1}$ gives a loss of at least
\begin{equation}\label{eq:loss}
 (a-o(1))D n^{a-1}
\end{equation}
relative to $A(n-b)_a$.

For every ordered distinct $b$-tuple $f$ write
$x_f'=|N(f)\cap(U\cup Y)|$ and $y_f'=|N(f)\cap W'|$.
We first bound the $x_f'$ terms for tuples with an entry outside $U$.
Every exterior vertex has at most $t-1$ neighbours in $Y$ by adjoining
the $c$ rows of $U$. To count $(x_f')_a$, choose the position and value
of an exterior entry and then its ordered $a$ neighbours in $U\cup Y$.
Any $s$ of these neighbours have at most $t-1$ common rows, using
symmetry of adjacency. It follows that
\[
 \sum_{f\not\subseteq U}(x_f')_a\le b n(t+c-1)^a(t-1)^{b-1}.
\]
By $x^a=O_a(1+(x)_a)$ on nonnegative integers, the sum of $(x_f')^a$
over these tuples is $O(n^b+n(t+c)^{a+b-1})$. This is $o(n^{a-1})$
unless $s=2$, $b=1$, since the gap for the second term is
$s-b-1+s(b-1)/a$. In the exception $x_f'\le t$, whence
$\sum(x_f')^a\le nt^a\le(1+o(1))n^{a-1}$ by $C<1$.

For an ordered $a$-list $g$ in $W'$, repetitions allowed, let $m_g$
be its common degree. Counting over all ordered distinct $b$-tuples,
\[
 \sum_f (y_f')^a=\sum_g(m_g)_b,\qquad
 \sum_g(m_g)_s\le n^s(t-1)^a .
\]
Using $(m)_b=O_s(1+(m)_s^{b/s})$ and Hölder gives
\[
 \sum_f (y_f')^a
 \ll D^a+n^b(t-1)^{ab/s}D^{a(1-b/s)}
 =o(D n^{a-1}).
\]
Indeed $a(1-b/s)>1$ and $D=o(n)$. Since $(|N(f)|)_a\le
(x_f'+y_f')^a$ and $D\ge1$, Minkowski's inequality bounds the contribution
outside the core by $o(Dn^{a-1})$, or by $(1+o(1))Dn^{a-1}$ in the
exceptional case. Even the latter falls short of \eqref{eq:loss}
by at least $(a-1-o(1))Dn^{a-1}>\tfrac14 n^{a-1}$, as $a\ge3$.
This contradicts \eqref{eq:near}. Thus $D=0$ for all sufficiently large
orders. The sequential argument proves uniformity, completing
Theorem~\ref{th:structure}.
\hfill$\square$

\section{Scope and formal verification}\label{sec:scope}

The qualification on universal vertices in Theorem~\ref{th:structure}
is necessary. For $b=2$, $s=t=3$ and $a=4$, join an independent pair
to a four-cycle and $n-6$ further vertices isolated outside the pair.
The resulting graph is $K_{3,3}$-free. The independent pair gives
$\binom{n-2}4$ copies and each opposite pair in the cycle gives another.
With two universal vertices, every other vertex has at most two neighbours
outside those vertices. In addition, any pair of exterior vertices has at
most one exterior common neighbour, by adjoining one universal vertex.
Consequently a pair different from the universal pair cannot have four
common neighbours. Such a graph falls short of the construction.

For higher uniformity a natural question is to remove the strict
separation in \eqref{eq:sep}. If $p_i/s_i=p_1/s$ at a mismatched
later part, $Z_i$ can stay bounded at the transition. Then the first
conclusion of Lemma~\ref{lem:transfer} no longer applies at that step.
Formula \eqref{eq:multi} is asserted only under \eqref{eq:sep}.

\paragraph{Formal statements.}
The accompanying project uses Lean 4.34.1 and Mathlib.
The file \code{Statements.lean} prints the relevant definitions
and theorem statements in namespace \code{Thresholds}. An edge is a
finite set of vertices. The predicate \code{App.containsCone} asks for
one injection on the disjoint union of a base and $t$ new vertices
and all required edges. Applied to \code{Partite.complete}, this is
exactly containment of the forbidden complete multipartite hypergraph.
The count \code{Multi.images} divides the injection count by the order
of the automorphism group. The identity \code{App.copies\_eq\_ncard\_images}
identifies this quotient with the number of distinct edge images.
In the graph case \code{Window.graph\_count} identifies the labelled
count with its adjacency-matrix counterpart.

\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Result & Lean declaration in \code{Thresholds}\\
\midrule
Theorem~\ref{th:graph} & \code{Core.graph\_window}\\
Graph interpretation & \code{Core.graph\_free}, \code{Core.multiplicity}\\
Theorem~\ref{th:structure} with \eqref{eq:near} & \code{Core.complete\_core}\\
Extremizers & \code{Core.join\_attainable}, \code{Core.graph\_stability}\\
Theorem~\ref{th:multi} & \code{Multi.strict\_window}, \code{Multi.aut\_formula}\\
Example \eqref{eq:example} & \code{Multi.window\_133}\\
Lemma~\ref{lem:transfer} & \code{Soft.strict\_bound}, \code{Soft.critical\_bound}\\
Averaging the later parts & \code{Soft.concentration}\\
\bottomrule
\end{tabular}
\end{center}

Some translations in this table are made on paper.
For the near-maximizer assertion, apply \code{Core.complete\_core} to
the adjacency matrix, using the graph identities above with common-neighbour
cap $t-1$. Putting $z=C^{a/s}$ gives $z^b<A$ and
$n^s(t-1)^a\le z^s n^a$. The statement for extremizers is also
proved directly in the graph formalization.

For Theorem~\ref{th:multi}, the formalization indexes the parts from zero
and uses an auxiliary number $0\le\beta<\gamma$. At every later mismatch
\code{Multi.admissible} requires $(1-\beta)p_i\le s_i$. Taking the maximum
of $0$ and the finitely many $1-s_i/p_i$ at these mismatches shows that
such a $\beta$ exists exactly under \eqref{eq:sep}. The statement
\code{Multi.sharpWindow} gives a lower witness and an upper bound for every
host, eventually in $n$ and uniformly in $t$. Taking the maximum over the
finite set of uniform hosts gives \eqref{eq:multi}.

In Lemma~\ref{lem:transfer} we take the larger of the two constants
when both bounds apply. The formal proof uses finite error estimates
where Section~\ref{sec:bounded} uses a sequential argument.
The example concerning universal vertices at the start of this section
is proved on paper. The accompanying Python check covers $6\le n\le30$.

\paragraph{Use of AI.}
AI was used extensively for mathematical exploration, proof development,
literature searches, critical review, formalization, computation and writing.

\end{document}